\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=teal!65!black,citecolor=teal!65!black,urlcolor=teal!65!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\N}{\mathbb N}
\newcommand{\Lset}{\mathcal L}
\newcommand{\Eset}{\mathcal E}
\title{An eventually periodic binomid index outside the shifted lex-minimal monoid}
\author{Daniel Cahill\\\small Independent researcher, Ireland}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Caalim and Tanaka asked whether every eventually periodic binomid index is a finite sum of zero-prepending shifts of lexicographically minimal extensions of finite binomid indices. We give a negative answer. Our witness is binary, with a one at index three and at each even index at least six. It is an indecomposable element of the full monoid of binomid indices, is not a positive shift of any binomid index, and is not the lex-minimal extension of any finite prefix. The proof uses block-sum inequalities and explicit lexicographically smaller extensions of arbitrary prefix lengths. All infinite quantifiers in the counterexample are verified in Lean~4.
\end{abstract}

\section{The question and the counterexample}
An infinite sequence $e=(e_1,e_2,\ldots)$ of nonnegative integers is a \emph{binomid index} if
\begin{equation}\label{eq:binomid}
 \sum_{i=1}^{k}e_i\le\sum_{i=n-k+1}^n e_i\qquad(n\ge k\ge1).
\end{equation}
These inequalities express at the valuation level the integrality constraints for generalized binomial coefficients. Shapiro studied such questions for integer-valued sequences \cite{Shapiro}; Caalim and Tanaka studied the extension problem for the nonnegative indices themselves \cite{CT}. Write
\[
 S_n(e)=\sum_{i=1}^n e_i,\qquad S_0(e)=0.
\]
Condition \eqref{eq:binomid} is equivalent to superadditivity,
\begin{equation}\label{eq:super}
 S_{x+y}(e)\ge S_x(e)+S_y(e)\qquad (x,y\ge0).
\end{equation}
In fact the right side of \eqref{eq:binomid} is $S_n(e)-S_{n-k}(e)$, and taking $x=n-k$, $y=k$ gives the equivalence.

Let $\Lset$ be the set of lexicographically minimal infinite binomid extensions of finite binomid prefixes. Let $\Eset$ consist of all eventually periodic infinite binomid indices. For $\ell\ge0$, let $\sigma^\ell$ prepend $\ell$ zeros:
\[
 (\sigma^\ell v)_i=
 \begin{cases}
 0,&i\le\ell,\\
 v_{i-\ell},&i>\ell.
 \end{cases}
\]
Section 5 of \cite{CT} establishes the inclusion of the sum of the shifted sets in $\Eset$ and asks whether
\begin{equation}\label{eq:q}
 \Eset=\sum_{\ell\ge0}\sigma^\ell(\Lset).
\end{equation}
The sum here consists of finite sums, including the empty sum; the distinct selected shifts lie in a finite subset of $\N_0$. Our argument in fact allows arbitrary repetition of shift lengths. The later study \cite{CT2} determines preperiod and period information and describes the unshifted lex-minimal monoid. Those results do not give the reverse inclusion in \eqref{eq:q}.

\begin{theorem}\label{thm:main}
The equality \eqref{eq:q} is false. More precisely, define
\begin{equation}\label{eq:witness}
 w_i=\begin{cases}
 1,&i=3\text{ or }(i\ge6\text{ and }i\equiv0\pmod2),\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
Then $w\in\Eset$, but $w$ cannot be written as any finite sum of shifts of members of $\Lset$.
\end{theorem}

\section{Binomidness and indecomposability}
The first twelve entries of $w$ are
\[
\begin{array}{c|rrrrrrrrrrrr}
 i&1&2&3&4&5&6&7&8&9&10&11&12\\\hline
 w_i&0&0&1&0&0&1&0&1&0&1&0&1\\
 S_i(w)&0&0&1&1&1&2&2&3&3&4&4&5
\end{array}
\]
The tail is periodic of period two starting at six. To verify binomidness without a finite-window cutoff, write $a_r$ for the position of the $r$-th one, with $a_0=0$. Then
\[
 a_r=2r+\min(r,2),\qquad
 a_{r+s}\le a_r+a_s.
\]
Indeed, $\min(r+s,2)\le\min(r,2)+\min(s,2)$. Put $S_n=S_n(w)$. The inequality $a_{S_n}\le n$ holds for every $n\ge0$, and $S_{a_r}=r$. Consequently,
\[
 a_{S_x+S_y}\le a_{S_x}+a_{S_y}\le x+y,
 \qquad S_{x+y}\ge S_x+S_y.
\]
Thus $w$ satisfies \eqref{eq:binomid} for all window lengths.

\begin{lemma}\label{lem:atomic}
If $w=g^{(1)}+\cdots+g^{(r)}$, where each $g^{(j)}$ is a binomid index, some $g^{(j)}$ equals $w$ and all the remaining summands vanish.
\end{lemma}
\begin{proof}
All summands have nonnegative entries, so each is pointwise bounded by $w$. Exactly one summand, say $g$, has $g_3=1$. Its initial block of length three therefore has sum one. For each even $n\ge6$, the length-three block of $w$ at positions $n-1,n,n+1$ has a one only at its centre. Applying \eqref{eq:binomid} to the same block of $g$ forces $g_n=1$. At every zero of $w$, $g$ is zero. Hence $g=w$ and nonnegativity forces every other summand to vanish.
\end{proof}
Shifts preserve binomidness: if $S$ is the cumulative function of $v$, the cumulative function of $\sigma^\ell v$ is $S_{(n-\ell)_+}$, where $a_+=\max(a,0)$. Superadditivity and monotonicity of $S$, together with
\[
 (x-\ell)_++(y-\ell)_+\le (x+y-\ell)_+,
\]
give \eqref{eq:super} for the shifted sequence. Lemma~\ref{lem:atomic} therefore applies to the proposed shifted decompositions.

\section{Positive shifts and lex-minimality are impossible}
\begin{lemma}\label{lem:shift}
If $w=\sigma^\ell(v)$ with $v$ a binomid index, then $\ell=0$.
\end{lemma}
\begin{proof}
The one at index three forces $\ell\le2$. Suppose $\ell=1$ or $2$ and set $d=3-\ell$. The first one of $v$ is at $d$ and the second at $6-\ell>2d$. Thus $S_d(v)=S_{2d}(v)=1$, contrary to superadditivity $S_{2d}(v)\ge2S_d(v)$.
\end{proof}

\newpage
\begin{lemma}\label{lem:notlex}
The sequence $w$ does not belong to $\Lset$.
\end{lemma}
\begin{proof}
Its cumulative function is
\begin{equation}\label{eq:S}
 S_t=\begin{cases}
 0,&0\le t\le2,\\
 1,&3\le t\le5,\\
 \lfloor t/2\rfloor-1,&t\ge6.
 \end{cases}
\end{equation}
For $t>0$ we have $2S_t<t$, and for $t\ge6$ we have $2S_t\le t-2$. Fix an even $n\ge12$. Every positive split $x+y=n$ has at least one summand at least six. Applying these two bounds yields
\[
 2(S_x+S_y)<n-2=2S_n,
 \qquad S_x+S_y<S_n.
\]
This already contradicts the greedy extension criterion in \cite[Lemma 1]{CT} at all sufficiently remote even positions. We give a direct extension argument, which also proves the statement without invoking that criterion.

Fix any finite prefix length $m\ge0$. Choose an even $n\ge12$ with $n>m$; for example $n=2(m+6)$. Define a new infinite sequence
\[
 u_i=\begin{cases}
 w_i,&i<n,\\
 0,&i=n,\\
 1,&i>n.
 \end{cases}
\]
Let $T_t=S_t(u)$. We have
\begin{equation}\label{eq:T}
 T_t=\begin{cases}
 S_t,&t<n,\\
 S_n-1+t-n,&t\ge n.
 \end{cases}
\end{equation}
For $x+y<n$, superadditivity follows from that of $S$. For $x+y=n$ and $x,y>0$, the strict split inequality gives
\[
 T_x+T_y=S_x+S_y\le S_n-1=T_n;
\]
if either split part is zero, equality holds. Thus $T$ is superadditive on sums up to $n$.

Every increment of $T$ is zero or one, so $T_t\le t$ and $T_b\le T_a+(b-a)$ for $0\le a\le b$. Now suppose $x+y>n$. If $x\ge n$, equation \eqref{eq:T} gives $T_{x+y}=T_x+y\ge T_x+T_y$; the argument for $y\ge n$ is symmetric. Otherwise $x,y<n$. We have $0<n-x<y$ and therefore
\[
 T_x+T_y
 \le T_x+T_{n-x}+y-(n-x)
 \le T_n+x+y-n
 =T_{x+y}.
\]
This proves superadditivity on every pair of indices, so $u$ is a binomid index. It agrees with $w$ on the first $m$ entries and is strictly lexicographically smaller: the first differing entry is at $n$, with $u_n=0<1=w_n$. Since $m$ was arbitrary, no finite prefix generates $w$ as its lex-minimal extension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We have proved $w\in\Eset$. If $w$ were a finite sum of shifted lex-minimal extensions, Lemma~\ref{lem:atomic} would give $w=\sigma^\ell v$ for some $v\in\Lset$. Lemma~\ref{lem:shift} gives $\ell=0$, so $w=v\in\Lset$, contrary to Lemma~\ref{lem:notlex}. This excludes every finite shifted decomposition, even ones with repeated shift lengths.
\end{proof}

\newpage
\section{Formal verification and scope}
The supplementary Lean~4 project formalizes the literal one-based inequalities \eqref{eq:binomid}, their equivalence to \eqref{eq:super}, eventually periodic sequences, zero-prepending shifts, and strict lexicographic order on all infinite natural-valued sequences. The main declarations are:
\begin{itemize}
 \item \texttt{BinomidShifts.original\_counterexample}: witness binomidness, eventual periodicity, exclusion from the finite-support sum, and exclusion from arbitrary finite sums with repeated shift lengths.
 \item \texttt{BinomidShifts.original\_question\_refuted}: the negation of the universal equivalence in \eqref{eq:q}.
\end{itemize}
The formal proof verifies \eqref{eq:S} directly by the cumulative recurrence and establishes superadditivity by integer case analysis, an alternative to the positions argument in Section 2. Indecomposability is proved for arbitrary finite index sets. The lex-minimality exclusion constructs the comparator for every prefix length, proves \eqref{eq:T} and its all-index superadditivity, and verifies literal strict lexicographic comparison. None of the universal statements is inferred from a search over finite prefixes.

The project pins Lean 4.19.0 and Mathlib at commit \texttt{c44e0c8ee63c}. A clean build with trust level zero and a declaration-level axiom audit are supplied. No unproved obligations, added axioms, native decision procedures or external computational certificates are used in the theorem proof. We do not claim a characterization of all indecomposable binomid indices, optimality of the witness, or an answer to other questions in \cite{CT}.

\paragraph{AI assistance.}
AI assistance was extensive in the mathematical development, formal proof, checking and manuscript preparation under the author's research direction. The ordinary and formal arguments were independently checked; this is not a claim of external peer review or an exhaustive priority guarantee.

\end{document}